\documentclass[11pt]{article}
\usepackage[margin=1.1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,lmodern,microtype,tikz}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Strongly orthonormal bases do not characterize inner product spaces},pdfauthor={August Norman}}
\newtheorem{theorem}{Theorem}\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{remark}\newtheorem{remark}[theorem]{Remark}
\newcommand{\R}{\mathbb R}\newcommand{\ip}[2]{\langle #1,#2\rangle}
\title{Strongly orthonormal bases do not characterize inner product spaces}
\author{August Norman}\date{2 January 2027}
\begin{document}\maketitle\emergencystretch=3em
\begin{abstract}
Sain, Paul and Debnath conjectured that a smooth real normed space of finite dimension at least $3$ is an inner product space if and only if every unit vector belongs to a basis that is strongly orthonormal in the sense of Birkhoff and James. We give a counterexample in every dimension $n\ge3$. Its norm is smooth and strictly convex, and is obtained by rotating a plane curve made of parabola and ellipse arcs. The proof was generated by an AI model and has been checked in the Lean proof assistant.
\end{abstract}

\section{Introduction}
Let $X$ be a real normed space of finite dimension $n$. Following \cite{PSJ,SPD}, a basis $x_1,\dots,x_n$ of unit vectors is \emph{strongly orthonormal} (in the sense of Birkhoff and James) if for each $i$
\[
\|x_i\|<\Bigl\|x_i+\sum_{j\ne i}\lambda_jx_j\Bigr\|\qquad\text{whenever the scalars }\lambda_j\ (j\ne i)\text{ are not all }0 .
\]
In an inner product space every unit vector belongs to such a basis, namely to an orthonormal one. Sain, Paul and Debnath conjectured the converse for smooth spaces, and proved it for the spaces $(\R^n,\|\cdot\|_p)$.
\begin{quote}
\textbf{Conjecture 2.11 of \cite{SPD}.} A finite dimensional ($\ge3$) real smooth normed linear space is an inner product space iff given any element on the unit sphere of the space there exists a strongly orthonormal Hamel basis in the sense of Birkhoff--James containing that element.
\end{quote}

\begin{theorem}\label{main}
For every $n\ge3$ there is a norm on $\R^n$ that is smooth and strictly convex and does not come from an inner product, such that every unit vector belongs to a strongly orthonormal basis. So the conjecture is false in every dimension $n\ge3$.
\end{theorem}
\noindent Here \emph{smooth} means that the norm is differentiable away from $0$.

\medskip\noindent\textbf{Earlier work.} The case $n=2$ was settled by Sain, Paul and Jha \cite[Theorem 4.3]{SPJ}: in a smooth strictly convex plane, every unit vector belongs to a strongly orthonormal basis if and only if the unit curve is a \emph{Radon curve}, that is, Birkhoff--James orthogonality is symmetric. Radon curves have been known since 1916 and need not be ellipses; see \cite{MS}. So in the plane the property does not force an inner product. In dimension at least $3$, symmetry of Birkhoff--James orthogonality does force one, by a theorem of James \cite{James}. The conjecture asks for less than symmetry: one good basis through each vector. Our counterexample is obtained by rotating a suitable Radon curve about an axis. We know of no earlier answer to the conjecture.

\section{The norm}
For $a\ge0$ and $t\in\R$ put
\begin{equation}\label{g}
g(a,t)=\begin{cases}\tfrac12\bigl(a+\sqrt{a^2+3t^2}\bigr)&\text{if }|t|\le a,\\[2pt] \dfrac{3(a^2+3t^2)}{8|t|}&\text{if }|t|\ge a,\ t\neq0.\end{cases}
\end{equation}
Both formulas give $\frac32a$ when $|t|=a$. Let $H=\R^{n-1}$ with its Euclidean norm $|\cdot|$ and inner product $\ip\cdot\cdot$. On $H\times\R=\R^n$ put
\[N(u,t)=g(|u|,t).\]
In the half plane $a\ge0$ the curve $g=1$ consists of the arc $a=1-\frac34t^2$ of a parabola, for $|t|\le\frac23$, and two arcs of the ellipses $a^2+3t^2=\frac83|t|$, for $|t|\ge\frac23$ (Figure \ref{fig}). Clearly $N(\lambda x)=|\lambda|N(x)$, and $N(x)>0$ for $x\ne0$.

\begin{figure}[ht]\centering
\begin{tikzpicture}[scale=2.1]
\draw[gray,->] (-1.35,0)--(1.45,0) node[right,black]{$a$};
\draw[gray,->] (0,-1.15)--(0,1.25) node[above,black]{$t$};
\draw[gray,dotted] (-.95,-.95)--(.95,.95) (-.95,.95)--(.95,-.95);
\foreach \s in {1,-1}{
\draw[very thick,blue!70!black,domain=-.66667:.66667,samples=60] plot ({\s*(1-.75*\x*\x)},\x);
\draw[very thick,orange!85!black,dashed,domain=-.66667:.66667,samples=60] plot (\x,{\s*(8/3+sqrt(64/9-12*\x*\x))/6});}
\fill (1,0) circle(.02) node[below right]{$1$} (0,.8889) circle(.02) node[above right]{$\frac89$} (.6667,.6667) circle(.02) node[right=2pt]{$(\frac23,\frac23)$};
\end{tikzpicture}
\caption{The curve $g(|a|,t)=1$: parabola arcs (solid) and ellipse arcs (dashed). Rotating it about the $t$-axis gives the unit sphere of $N$.}\label{fig}
\end{figure}

\noindent\textbf{Parameters.} Every $(a,t)\ne(0,0)$ with $a,t\ge0$ is a positive multiple of one of
\[A_s=(3-s^2,\,2s),\qquad B_m=(m,1)\qquad(0\le s,m\le1),\]
the first if $t\le a$ and the second if $t\ge a$. (If $t\le a$, take $s=3t/(a+\sqrt{a^2+3t^2})$.) On the diagonal both apply, with $s=1$ and $m=1$. Since $(3-s^2)^2+3(2s)^2=(3+s^2)^2$, formula \eqref{g} gives
\begin{equation}\label{vals}
g(A_s)=3,\qquad g(B_m)=\tfrac38(3+m^2).
\end{equation}

\noindent\textbf{Support functionals.} For $(a,t)\ne(0,0)$ with $a,t\ge0$ define $(P,Q)=(P,Q)(a,t)$, depending only on the ray through $(a,t)$, by
\begin{equation}\label{PQ}
(P,Q)=\Bigl(\frac{3}{3+s^2},\frac{3s}{3+s^2}\Bigr)\ \text{at }A_s,\qquad (P,Q)=\Bigl(\tfrac34m,\ \tfrac38(3-m^2)\Bigr)\ \text{at }B_m.
\end{equation}
Both give $(\frac34,\frac34)$ on the diagonal. For $t<0$ put $P(a,t)=P(a,-t)$ and $Q(a,t)=-Q(a,-t)$; this is consistent, since $Q=0$ when $t=0$. Note that $P\ge0$, with $P=0$ only if $a=0$, and that $Q$ has the sign of $t$.

\begin{lemma}\label{plane}
Let $a,c\ge0$ and $t,d\in\R$ with $(a,t)\ne(0,0)$, and let $(P,Q)=(P,Q)(a,t)$. Then $Pa+Qt=g(a,t)$ and
\[Pc+Qd\le g(c,d),\]
with equality only if $(c,d)$ is a nonnegative multiple of $(a,t)$.
\end{lemma}
\begin{proof}
By symmetry let $t\ge0$. The first claim follows from \eqref{vals} and \eqref{PQ}. Let first $d\ge0$ and $(c,d)\neq(0,0)$. All terms are homogeneous, so we may take $(c,d)$ to be some $A_r$ or $B_r$ with $0\le r\le1$. The difference $g(c,d)-(Pc+Qd)$ is then as follows.
\[\renewcommand{\arraystretch}{1.9}
\begin{array}{ll}
\text{$(a,t)$ on the ray of $A_s$, $(c,d)=A_r$:}&\dfrac{3(s-r)^2}{3+s^2};\\
\text{$(a,t)$ on the ray of $B_s$, $(c,d)=B_r$:}&\dfrac38(s-r)^2;\\
\text{$(a,t)$ on the ray of $A_s$, $(c,d)=B_r$:}&\dfrac{3\bigl[(1-s)^2(3+r^2)+2(1+s)(1-r)^2+4(1-s)(1-r)\bigr]}{8(3+s^2)};\\
\text{$(a,t)$ on the ray of $B_s$, $(c,d)=A_r$:}&\dfrac34\bigl[(1-s)(1-r)(4+s+r)+(s-r)^2\bigr].
\end{array}\]
In the third line the bracket equals $(3+s^2)(3+r^2)-8(s+r)$. All four expressions are nonnegative. The first two vanish only if $s=r$, and the last two only if $s=r=1$. In each case $(a,t)$ and $(c,d)$ lie on the same ray.

If $d<0$, then $Q\ge0$ gives $Pc+Qd\le Pc+Q|d|\le g(c,|d|)=g(c,d)$. Equality in both places would give $Q=0$, and $(c,|d|)=\lambda(a,t)$ with $\lambda\geq 0$. But $Q=0$ means $t=0$, and then $d=0$, a contradiction. So the inequality is strict.
\end{proof}

For $x=(u,t)\ne0$ in $H\times\R$ write $u=ae$ with $a=|u|$ and $|e|=1$ (any unit vector $e$ if $u=0$), and with $(P,Q)=(P,Q)(a,t)$ define the linear functional
\[F_x(v,d)=P\ip ev+Qd .\]
It does not depend on the choice of $e$ when $u=0$, since then $P=0$. Also $F_{\lambda x}=F_x$ for $\lambda>0$.

\begin{lemma}\label{space}
For $x\neq0$ we have $F_x(x)=N(x)$ and $F_x(y)\le N(y)$ for all $y$, with equality only if $y$ is a nonnegative multiple of $x$. Moreover, $F_x$ depends continuously on $x\ne0$.
\end{lemma}
\begin{proof}
The first claim is $Pa+Qt=g(a,t)$. Let $y=(v,d)$. By the Cauchy--Schwarz inequality and Lemma \ref{plane},
\[F_x(y)=P\ip ev+Qd\le P|v|+Qd\le g(|v|,d)=N(y).\]
If equality holds, then $(|v|,d)=\lambda(a,t)$ with $\lambda\ge0$. If $a>0$, then $P>0$, so $\ip ev=|v|$ and $v=|v|e=\lambda u$. If $a=0$, then $v=0=\lambda u$. So $y=\lambda x$.

For continuity write $F_x(v,d)=\frac Pa\ip uv+Qd$ and express the coefficients through $a$ and $t$. If $|t|\le a$, they are
\[\frac Pa=\frac1{2a}\Bigl(1+\frac a{\sqrt{a^2+3t^2}}\Bigr),\qquad Q=\frac{3t}{2\sqrt{a^2+3t^2}}.\]
If $|t|\ge a$, they are $\frac Pa=\frac3{4|t|}$ (also used when $a=0$) and $Q=\frac38\bigl(3-\frac{a^2}{t^2}\bigr)\frac t{|t|}$. These formulas are continuous on the two closed regions without the origin, and they agree where $|t|=a$.
\end{proof}

\section{Proof of Theorem \ref{main}}
\textbf{$N$ is a strictly convex norm.} If $x+y\ne0$, put $F=F_{x+y}$. Then $N(x+y)=F(x)+F(y)\le N(x)+N(y)$. If equality holds, then $x$ and $y$ are both nonnegative multiples of $x+y$ by Lemma \ref{space}. If $x+y=0$, the triangle inequality is trivial.

\medskip\noindent\textbf{$N$ is smooth.} Let $x\ne0$ and let $y\neq0$ be close to $x$. Lemma \ref{space} gives $F_x(y)\le N(y)$ and $F_y(x)\le N(x)$, so
\[0\le N(y)-N(x)-F_x(y-x)\le(F_y-F_x)(y-x)=o(|y-x|),\]
because $F_y\to F_x$ as $y\to x$. So $N$ is differentiable at $x$ with derivative $F_x$.

\medskip\noindent\textbf{$N$ does not come from an inner product.} Let $e\in H$ be a unit vector. Then $N(e,0)=1$, $N(0,1)=\frac98$ and $N(e,1)=N(e,-1)=\frac32$. The parallelogram law would give $\frac92=2\bigl(1+\frac{81}{64}\bigr)=\frac{145}{32}$, which is false.

\medskip\noindent\textbf{The basis.} Let $x=(ae,t)$ be a unit vector, with $a\ge0$ and $|e|=1$, and let $(P,Q)=(P,Q)(a,t)$. Extend $e$ to an orthonormal basis $e,f_1,\dots,f_{n-2}$ of $H$ and put
\[z_0=(-Qe,\,P),\qquad z=z_0/N(z_0),\qquad y_i=(f_i,0).\]
We have $z_0\ne0$, since $(P,Q)\neq(0,0)$, and $N(y_i)=1$. We claim that each of $F_x$, $F_z$, $F_{y_1},\dots,F_{y_{n-2}}$ vanishes on the $n-1$ vectors among $x,z,y_1,\dots,y_{n-2}$ other than its own.
\begin{itemize}
\item On vectors $(ce,d)$ the functional $F_x$ is $Pc+Qd$, so $F_x(z_0)=0$.
\item $F_z(x)=0$. By symmetry let $t\ge0$. If $(a,t)$ is on the ray of $A_s$, then $z_0$ is a positive multiple of $(-se,1)$. By \eqref{PQ} for $B_s$, with $-e$ in place of $e$, the functional $F_z$ is a multiple of $(ce,d)\mapsto-2sc+(3-s^2)d$, which vanishes at $(c,d)=A_s$. If $(a,t)$ is on the ray of $B_m$, then $z_0$ is a positive multiple of $(-(3-m^2)e,2m)$. By \eqref{PQ} for $A_m$, $F_z$ is a multiple of $(ce,d)\mapsto-c+md$, which vanishes at $(c,d)=B_m$.
\item $F_x$ and $F_z$ vanish on every $y_i$, because $\ip e{f_i}=0$.
\item $F_{y_i}(v,d)=\ip{f_i}v$, by \eqref{PQ} for $A_0$. This vanishes on $x$, on $z$ and on $y_j$ for $j\ne i$.
\end{itemize}
Name these vectors $b_1,\dots,b_n$. Since $F_{b_i}(b_i)=1$ and $F_{b_i}(b_j)=0$ for $j\ne i$, they are linearly independent, so they form a basis of $\R^n$. Let $w=\sum_{j\ne i}\lambda_jb_j$ with not all $\lambda_j$ zero. Then $w\ne0$ and $F_{b_i}(w)=0$, so
\[N(b_i+w)\ge F_{b_i}(b_i+w)=N(b_i).\]
If equality held, Lemma \ref{space} would give $b_i+w=\lambda b_i$, and applying $F_{b_i}$ would give $\lambda=1$ and $w=0$. So $N(b_i+w)>N(b_i)$, and the basis is strongly orthonormal. It contains $x$. \qed

\begin{remark}
The same argument works for other curves. Let $g$ be a smooth strictly convex norm on $\R^2$ with $g(a,t)=g(|a|,|t|)$ whose unit curve is a Radon curve. Then $N(u,t)=g(|u|,t)$ is a smooth strictly convex norm on $\R^n$ in which every unit vector belongs to a strongly orthonormal basis. To see the last part, let $x=(ae,t)$, let $z$ be a unit vector in the plane $\Pi$ spanned by $(e,0)$ and $(0,1)$ that is orthogonal to $x$ in both orders, and let $y_i$ be the unit multiple of $(f_i,0)$. The reflection that fixes $\Pi$ and maps each $f_i$ to $-f_i$ preserves $N$, and so does each reflection $f_i\mapsto-f_i$. Averaging over these reflections gives the required inequalities, and strict convexity makes them strict. For instance, if $1<p<\infty$, $p\neq2$ and $\frac1p+\frac1q=1$, one can take
\[g(a,t)=\|(a,t)\|_p\ \text{ if }|t|\le|a|,\qquad g(a,t)=2^{1/p-1/q}\|(a,t)\|_q\ \text{ if }|t|\ge|a| .\]
This was the first example we found. The one above has the advantage that its proof needs only square roots and polynomial identities. This remark is not part of the Lean proof.
\end{remark}

\section{Computer verification and use of AI}
Theorem \ref{main} has been checked in Lean 4 with Mathlib, for every $n\ge3$, with the norm $N$ above. The proof has no gaps (\texttt{sorry}) and uses only the axioms \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}. The files are at \url{https://github.com/purritolover/open-problems}, in \texttt{results/strongly-orthonormal-bases/lean}. The definitions and the conjecture are in \texttt{Statement.lean}, and the theorem is \texttt{exists\_counterexample} in \texttt{Main.lean}.

August Norman directed the project and chose to pursue open questions of this kind. Claude (Opus 5.6, Anthropic), an AI model, selected the question, found the counterexample and the proof, and wrote the text and the Lean files. A separate session of the same model checked the first version of the argument, found the simpler curve used here, and wrote the Lean proof.

\end{document}